\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx,mathrsfs}
\usepackage{amsthm,xcolor}
\usepackage[
  hypertexnames=false,colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Cooling, Selection, and Self-Similar Attraction in an Isolated Granular Gas},
  pdfauthor={Jiaxu Wen}
]{hyperref}
\definecolor{inkblue}{rgb}{0.04,0.30,0.51}\hypersetup{allcolors=inkblue}

\DeclareMathOperator{\RePart}{Re}

\DeclareMathOperator{\dist}{dist}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\begin{document}

\title{Cooling, Selection, and Self-Similar Attraction in an Isolated Granular Gas}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Provincial Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.0.0, 2 January 2027}

\begin{abstract}
Does a freely cooling, spatially homogeneous granular gas forget its initial velocity distribution once the cooling speed scale is removed? For the homogeneous inelastic hard-sphere Boltzmann equation, requiring cumulative collisional energy dissipation to be paid from the initial kinetic energy selects a unique isolated flow for every centered finite-energy probability density. Without this energy-budget condition, an incoming flux from infinite velocity generates a continuum of finite-energy stationary profiles at every allowed restitution law and permits weak continuations from smooth compactly supported data whose root-mean-square shapes fail even to converge narrowly. On the isolated flow, we establish three regimes of self-similar attraction. First, for each fixed dimension $N\ge 2$ and allowed angular scattering law, there is a near-elastic threshold above which the selected profile is unique and attracts all centered finite-energy densities in $L^1$ and every polynomial weight, with a common exponential rate for the normalized shape after entry and exact removal of the slow dilation mode by a time shift. Second, in three dimensions with nearly uniform scattering, computer-assisted continuous interval bounds establish radial uniqueness and exponential attraction on an unquantified neighborhood of the entire restitution interval $[0,171/256]$. Third, in a neighborhood of uniform three-dimensional scattering at complete inelasticity ($e=0$), every spherical harmonic degree is linearly stable, yielding local nonlinear attraction and a one-time weak-observation basin criterion; any nonconverging orbit must sustain uniformly positive angular excess dissipation at all sufficiently late times. Conversely, at any allowed law, a strictly growing mode at a radial selected profile forces repeated departures from it on a residual set of physical data. Closing the gap between linear angular decay and global nonlinear attraction remains open.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

An isolated, spatially homogeneous dilute gas of inelastic hard spheres cools monotonically by binary collisions. In the scaling hypothesis of Ernst and Brito~\cite[Sec.~I, Eqs.~(I.1)--(I.2)]{ErnstBrito2002}, the velocity distribution approaches a universal self-similar homogeneous cooling state once velocities are rescaled by the instantaneous root-mean-square (rms) speed, with overpopulated high-energy tails replacing the elastic Maxwellian. Making this physical picture rigorous for the homogeneous inelastic hard-sphere Boltzmann equation raises two coupled questions: which weak solutions actually represent an isolated cooling gas, and for which restitution coefficients $e$ and angular scattering laws does a single self-similar profile attract \emph{all} centered finite-energy initial velocity densities?

The Cauchy theory and self-similarity conjectures were developed by Mischler, Mouhot, and Rodriguez Ricard~\cite{MMR06,MM06,MM09}. We use the arXiv versions for equation and theorem numbers. Two distinct obstructions have kept the global picture incomplete. First, at the level of weak finite-energy solutions, the collision integral at infinite speed can act as a hidden energy reservoir, supporting algebraic-tail cascades~\cite{BenNaimMachta2005,BenNaimMachtaMachta2005} that violate profile uniqueness. Second, even after isolating the physical cooling flow, proving global attraction away from the elastic limit $e\uparrow 1$ must handle both radial shape relaxation and nonradial (anisotropic) perturbations, where standard elastic entropy and Fisher-information arguments~\cite[Sec.~3]{ImbertSilvestreVillani2024} no longer apply directly because collisions shrink the relative speed, and where Maxwell-model contractions~\cite[Theorems~5 and 7]{BolleyCarrillo2006} or one-dimensional exponent continuations~\cite[Theorem~1.2]{ABCLT2024} do not transfer to the degree-one hard-sphere collision rate.

Here we resolve the selection problem completely, extend global attraction near elasticity to all centered finite-energy densities for each allowed angular law without assuming Lipschitz regularity or an initial third moment, prove radial uniqueness and attraction across a connected interval covering $[0,171/256]$ in three-dimensional nearly uniform scattering, establish linear stability of all angular degrees at uniform 3D complete inelasticity $e=0$, and give necessary conditions for a finite-amplitude failure of attraction despite linear stability.

\subsection{Kinetic equation, forward law, and isolated flow}
\label{sec:model}

Fix dimension $N\ge 2$ and restitution coefficient $0<e<1$, also admitting complete inelasticity $e=0$ when $N=3$. We work with centered probability densities $f$ on $\mathbb{R}^N$ ($\int f\,dx=1$, $\int x f\,dx=0$), writing $D_a$ for the pushforward by $x\mapsto ax$, $m_k(P)=\int |x|^k\,dP$, $E(P)=m_2(P)$, and $\|h\|_k=\int (1+|x|^k)\,d|h|$ for the norm of $L^1_k=L^1((1+|x|^k)dx)$. For relative velocity $u=x-y$ and parameters $\beta=(1+e)/4$, $\lambda=2\beta=(1+e)/2$, the forward weak collision operator $Q=Q_e$ is defined on observables $\phi$ by
\begin{equation}
\begin{gathered}
x'=(1-\beta)x+\beta y+\beta|u|\sigma,\quad y'=x+y-x',\\
K_\phi(x,y)=|u|\langle \phi(x')+\phi(y')-\phi(x)-\phi(y)\rangle,\\
\langle Q(P,P),\phi\rangle=\tfrac12\iint K_\phi(x,y)\,dP(x)\,dP(y).
\end{gathered}
\label{eq:collision}
\end{equation}
Here $\langle\cdot\rangle$ averages over $\sigma\in S^{N-1}$ with probability measure $b(\hat{u}\cdot\sigma)\,d\sigma$, where $b$ is nondecreasing, convex in the interior, and bounded above and below by positive constants. Symmetric polarization defines $Q(P,H)$. We set
\begin{equation}
\begin{gathered}
z=\tfrac{1-\hat u\cdot\sigma}{2},\quad b_1=\tfrac{\langle z\rangle}{4},\quad d=(1-e^2)b_1,\quad \gamma=1-e,\\
J(P,H)=\iint |x-y|^3\,dP(x)\,dH(y),\; J(P)=J(P,P).
\end{gathered}
\end{equation}
Each collision reduces pair kinetic energy by $2\lambda(1-\lambda)z|u|^2$, so formal quadratic testing gives $\dot{E}=-dJ(f)$.

Equation~\eqref{eq:collision} is the forward collision rule of Refs.~\cite{MMR06,MM06,MM09} (Supplement~\S1.1). For $e>0$, changing to inverse-collision variables with unoriented normal $n$ and $T=et_n/\sqrt{1-(1-e^2)t_n^2}$ ($t_n=|\hat{u}\cdot n|$) transforms the angular weight $t_n^{N-3}b(1-2t_n^2)$ into a factor that agrees with the inverse-gain weight $T^{N-3}b(1-2T^2)$ printed in Ref.~\cite[Eqs.~(1.3), (1.4), (1.24)]{MM06} only when $N=3$ and $b$ is constant almost everywhere; for $b(c)\propto 2+c$ in 3D, even the integrated inverse gain is larger (Supplement~\S1.1). We use the forward rule~\eqref{eq:collision} throughout, including at $e=0$.

Among nonnegative $C([0,T];L^1_2)$ weak solutions of $\partial_t f=Q(f,f)$ on compactly supported tests, we select the \emph{isolated flow} by the energy-budget inequality
\begin{equation}
E(f_t) + d\int_a^t J(f_v)\,dv \le E(f_a), \qquad 0\le a < t.
\label{eq:budget}
\end{equation}
Because centering implies $m_3\le J\le 8m_3$, Eq.~\eqref{eq:budget} is equivalent to local time integrability of the raw third moment through $t=0$, which justifies quadratic testing and upgrades~\eqref{eq:budget} to equality. Passing to the rescaled cooling clock $s=\gamma^{-1}\log(1+\gamma t)$ and $P_s=D_{1+\gamma t}f_t$, and separately to the unit-energy rms shape $S(P)=D_{a_P}P$ ($a_P=E(P)^{-1/2}$) on the intrinsic collision clock $d\theta=\sqrt{E(P_s)}\,ds=\sqrt{E(f_t)}\,dt$, yields
\begin{align}
\partial_s P &= Q(P,P)-\gamma\nabla\cdot(xP), \nonumber\\
E' &= 2\gamma E - dJ(P), \qquad a_P' + \gamma a_P = \tfrac{d}{2}J(S(P)), \nonumber\\
\partial_\theta p &= Q(p,p)-b_p\nabla\cdot(xp), \quad p=S(P), \quad b_p=\tfrac{d}{2}J(p),
\label{eq:rescaled}
\end{align}
where primes denote $\partial_s$. We take the $t\to\infty$ limit at fixed $(N,e,b)$. A \emph{weak root} at drift $\tau>0$ is a centered finite-energy probability density solving $Q(G,G)=\tau\nabla\cdot(xG)$ on compact tests; a \emph{selected profile} additionally satisfies $m_3(G)<\infty$ (the default drift is $\tau=\gamma$, related to the unit-drift convention of Ref.~\cite{MM06} by $D_{1+t}f_t\to D_{1/\gamma}G$ whenever $P_s\to G$).

\subsection{Main results}
\label{sec:results}

In this article, flux denotes the defect in the critical moment balance, Eq.~\eqref{eq:flux}; the corresponding energy cost diverges. We distinguish isolated cooling from incoming-flux dynamics at every allowed law.

\begin{theorem}[Selection and incoming-flux nonuniqueness]
\label{thm:selection}
For every allowed $(N,e,b)$ and every centered finite-energy probability density $f_0$, there is a unique isolated flow~\eqref{eq:budget}, and each law admits a radial selected profile. Conversely, for the unrestricted weak equation in $C([0,T];L^1_2)$:
\begin{enumerate}
\item[(i)] At unit drift, every energy $E>E_c=1/(2d^2)$, and separately every incoming flux $I>0$, is realized by a radial weak root with finite energy and infinite third moment.
\item[(ii)] From every radial finite-energy probability density (including smooth compactly supported bumps), there exist weak continuations with time-varying incoming flux whose rms shapes $S(P_s)$ fail even to converge narrowly as $s\to\infty$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:selection} clarifies Conjectures~1 and~2 of Ref.~\cite[Sec.~5]{MM06}: profile uniqueness fails on the full finite-energy domain at every law, whereas the energy budget~\eqref{eq:budget} isolates the physical branch. On that isolated flow, our next three theorems map out self-similar attraction across the restitution axis (Fig.~\ref{fig:coverage}).

\begin{figure}[tb]
\centering
\includegraphics[width=\columnwidth]{fig_restitution_coverage.pdf}
\caption{Coverage for the isolated flow~\eqref{eq:budget}. Top: global attraction for fixed $N,b$ above $e_1(N,b)$ (Theorem~\ref{thm:nearelastic}). Bottom: in 3D, the two uniform-scattering weights cover $[0,171/256]$ continuously. Radial attraction extends to~\eqref{eq:region} (Theorem~\ref{thm:radial}). Near uniform $e=0$, all angular degrees are stable and nonconvergence requires~\eqref{eq:sustained} (Theorem~\ref{thm:angular}). Hatched margins and the gap are schematic.}
\label{fig:coverage}
\end{figure}

\begin{theorem}[Global attraction near elasticity]
\label{thm:nearelastic}
Fix $N\ge 2$ and an allowed angular law $b$. There exists $e_1(N,b)<1$ such that for every $e\in(e_1(N,b),1)$, the selected profile $G_e$ is unique and attracts all centered finite-energy densities $f_0$ in $L^1$ and in every fixed polynomial weight. Moreover, there exist common constants $C,c>0$ independent of $e$ and $f_0$ such that, after an individual entry time $s_0$, the rms shape obeys $\|S(P_s)-S(G_e)\|_4\le Ce^{-c(s-s_0)}$, and a trajectory-dependent time shift $\delta$ removes the slow dilation mode: $\|P_s-D_{\ell(s)}G_e\|_4\le C'e^{-c(s-s_0)}$ where $\ell(s)=(1+\gamma t)/[1+\gamma(t+\delta)]$. In unit drift, the unshifted fourth-weight error is $O_{e,f_0}((1+t)^{-1})$.
\end{theorem}

Theorem~\ref{thm:nearelastic} applies to each fixed allowed angular law $b$ (without Lipschitz regularity) and to all finite-energy data (without initial third-moment bounds). Away from elasticity, we specialize to three dimensions with nearly uniform scattering, measured by $\delta_b=\int_{S^2}|b(n\cdot\sigma)-(4\pi)^{-1}|\,d\sigma$ ($n\in S^2$ arbitrary).

\begin{theorem}[Connected radial region in 3D nearly uniform scattering]
\label{thm:radial}
There exists $\epsilon>0$ such that for every allowed three-dimensional law $(e,b)$ in the region
\begin{equation}
N=3, \qquad \dist(e,[0,171/256]) + \delta_b < \epsilon,
\label{eq:region}
\end{equation}
the radial selected profile $G_{e,b}$ is unique and attracts every radial finite-energy density in $L^1$ and every polynomial weight, exponentially in fourth weight in $s$ after entry. For arbitrary centered finite-energy data in~\eqref{eq:region}, convergence $P_s\to G_{e,b}$ in $L^1$ is equivalent to approach to the radial class $\|P_s-\bar{P}_s\|_{L^1}\to 0$ (the weak decomposition of Ref.~\cite{MM06}), where $\bar{P}=\mathcal{R}P$ denotes the rotation average.
\end{theorem}

The interval $[0,171/256]$ ($171/256\approx 0.668$) is established by continuous interval bounds rather than pointwise interpolation; the neighborhood width $\epsilon$ is not quantified, and whether the two regions overlap is unknown. At positive times, let $Z=P-\bar{P}$ and split the energy balance in~\eqref{eq:rescaled} into radial and angular parts:
\begin{equation}
\begin{gathered}
E'=R(P)-L(P),\\ R(P)=2\gamma E-dJ(\bar P),\quad L(P)=dJ(Z),
\end{gathered}
\label{eq:energy_split}
\end{equation}
where $L(P)>0$ whenever $P\ne\bar{P}$ (Sec.~\ref{sec:angular}).

\begin{theorem}[Angular stability, nonlinear basin, and growth obstruction]
\label{thm:angular}
\leavevmode
\begin{enumerate}
\item[(i)] \emph{All angular degrees at $e=0$.} For uniform 3D scattering at $e=0$, the linearization at the radial selected profile $G$ has no nonzero mass- and momentum-free mode $e^{\lambda s}h_0$ with $\RePart\lambda\ge 0$ and finite variation moments of every polynomial order. Consequently, full local exponential attraction in fourth weight holds throughout an unquantified neighborhood of this law.
\item[(ii)] \emph{One-time basin and sustained excess loss.} Near any law in~\eqref{eq:region} having no angular mode with $\RePart\lambda\ge 0$ (in particular near uniform 3D $e=0$), given $B<\infty$ and $a>0$, there exist $\eta>0$ and $T<\infty$ such that any isolated orbit satisfying $E(P_0)\le B$, $m_1(P_0)\ge a$, and $d_{\mathrm{BL}}(P_0,\bar{P}_0)<\eta$ at a single time enters the exponential basin of $G$ by time $T$. Here $d_{\rm BL}$ tests functions of sup norm and Lipschitz constant at most one. Taking $B,a$ from the common late bounds, any nonconverging orbit satisfies, for common $\eta,c_*>0$, all sufficiently late $s$ and all $T>0$,
\begin{equation}
\begin{gathered}
d_{\mathrm{BL}}(P_s,\bar{P}_s)\ge\eta, \quad L(P_s)\ge c_*,\\
\int_s^{s+T}R(P_v)\,dv \ge c_* T - B.
\end{gathered}
\label{eq:sustained}
\end{equation}
\item[(iii)] \emph{Obstruction from linear growth.} At \emph{any} allowed law $(N,e,b)$, if the linearization at a radial selected profile $G$ admits a nonzero mode $e^{\lambda s}h_0$ with $\RePart\lambda>0$ in the mass- and momentum-free space with all polynomial variation moments, then there exists $\eta>0$ such that $\limsup_{s\to\infty}\|P_s-G\|_{L^1}\ge\eta$ on a dense $G_\delta$ set in the space of centered $L^1_2$ probability densities and separately in the centered Schwartz probability densities with their Schwartz topology. By dilation there are strictly positive smooth examples of any prescribed positive initial energy.
\end{enumerate}
\end{theorem}

The Technical Supplement gives the complete proofs (\S\S1--10), the boundary construction (Appendix A) and the continuous shell bounds (Appendix B).

\section{Selection, Incoming Flux, and Compact Late Dynamics}
\label{sec:selection}

\subsection{The boundary at infinity}

The physical distinction between an isolated gas and a cascade-fed weak solution is governed by collisions of a fast particle against a slow background. Against a resting partner, the two post-collisional speed fractions are $A=[1-\lambda(2-\lambda)z]^{1/2}$ and $B=\lambda\sqrt{z}$, with $0<A,B<1$ and $A+B>1$ almost surely by momentum conservation. Defining $h(q)=\langle A^q+B^q\rangle-1$ and $\kappa_q=-h(q)$, strict decrease and $h(2)=-2d<0$ imply a unique simple zero $p_*\in(1,2)$ of $h$.

For a locally absolutely continuous radial test $\psi$ with $\psi(0)=0$ and $|\psi'(r)|\le Cr^{q-1}$ ($q\ge 1$), subtracting the two one-moving-input terms $J_\psi(r)=r\langle\psi(Ar)+\psi(Br)-\psi(r)\rangle$ isolates a lower-order error for unequal speeds. With $M=\max(|x|,|y|)$ and $m=\min(|x|,|y|)$,
\begin{equation}
|K_\psi(x,y)-J_\psi(|x|)-J_\psi(|y|)| \le C_q M^q m.
\label{eq:splitting}
\end{equation}
Testing the unit-drift weak equation with truncated powers $\min(r^q,L^q)$ ($1<q\le p_*$) and passing to the Mellin/Laplace transform along $q=p_*-z$ yields an exact flux-tail identity (Supplement~\S2.1): for any unit-drift weak root $P$, the nonnegative incoming flux
\begin{equation}
F = -p_* m_{p_*}(P) - \tfrac{1}{2}\iint K_{p_*}\,dP^{\otimes 2} \ge 0
\label{eq:flux}
\end{equation}
determines the tail limit,
\begin{equation}
\lim_{R\to\infty} R^{1+p_*} P(|x|>R) = \frac{F}{(1+p_*)[-h'(p_*)]},
\label{eq:tail}
\end{equation}
and satisfies $F=0$ if and only if $m_3(P)<\infty$. On a time interval $[a,b]$ the tail is that of $\int_a^b P_s\,ds$, and the flux is the integral of the right-hand side of~\eqref{eq:flux} plus $m_{p_*}(P_b)-m_{p_*}(P_a)$. Thus a positive flux at a root allows every moment strictly below $1+p_*$, including some above energy. The all-moments hypothesis in Ref.~\cite[Theorem~1 and remark after Theorem~2]{BGP} is stronger than a single such moment. A uniform Gaussian moment as in Ref.~\cite[Lemma~3.2, Eq.~(3.4)]{AJL} excludes the flux.

When $F>0$, the collision term carries an energy cascade from $|x|=\infty$ down to finite speeds~\cite{BenNaimMachta2005,BenNaimMachtaMachta2005}, sustaining a stationary finite-energy distribution even above the isolated stationary energy ceiling $E_c=1/(2d^2)$. Appendix~A of the Supplement constructs these states rigorously at every allowed law by closing the equation on a ball of radius $L$ with radial projection and a boundary reset at rate $\epsilon=O(L^{-p_*})$. As $L\to\infty$, the reset term vanishes in first-weighted variation (at cost $O(L^{1-p_*})$) while injecting a finite flux $F>0$ (and diverging energy $\sim FL^{2-p_*}$); prescribing the reset rate $L^{-p_*}j(s)$ with $j(s)=1+\frac{1}{2}\sin(s-s_0)$ produces oscillating continuations from any radial finite-energy datum whose rms shapes cannot converge even narrowly. In 3D uniform scattering, a radial positive-flux unit-drift root is even bounded, has finite entropy, satisfies $Q(G,G)\in L^1_2$, and obeys $\int |x|^2 Q(G,G)\,dx=-2E(G)$ (Supplement~Appendix~A.3): gain and loss separately have infinite second moment, so strict energy decrease alone does not exclude an incoming flux. For comparison, the elastic equation admits solutions with increasing energy~\cite{LW}; see also the particle analysis in Ref.~\cite[Sec.~7]{BBBC}. For $n$ centered particles with pair rates $|u|/n$ and uniformly bounded mean initial energies, convergence of the empirical laws in distribution at almost every time to a deterministic weak solution implies~\eqref{eq:budget} by Fatou's lemma (Supplement~Appendix~A.2).

\subsection{Compactness and the past-rigidity engine}

On the isolated flow~\eqref{eq:budget}, weighted $L^1_2$ sign estimates~\cite[Proposition~3.4, Eq.~(3.27)]{MMR06} with the integrable third-moment coefficient $\int_0^T m_3\,dt\le E(f_0)/d$ give uniqueness, continuous dependence, and instantaneous creation of all polynomial moments $m_k(t)\le C_k(1+t^{-k})$ for $k\ge 3$ (Supplement~\S2.2). In the intrinsic clock $\theta$, the normalized third moment $R_3=m_3/E^{3/2}$ satisfies $\partial_\theta R_3\le -\delta R_3^2+CR_3$ because $\kappa_3-3d\ge \lambda^3\langle z-z^{3/2}\rangle>0$. Compare the 3D coefficient condition in Ref.~\cite[Theorem~1.8 and Proposition~2.1]{AL}. Hence after an individual entry time, $E(P_s)$ is uniformly bounded above and away from zero, each fixed polynomial moment is uniformly bounded after its own entry time, and the collision frequency obeys $c_0(1+|x|)\le \nu_P(x)=\int|x-y|\,dP(y)\le C_0(1+|x|)$.

Pulling back the drift in~\eqref{eq:rescaled} represents $P_s$ as a decaying old term plus a two-collision gain integral over past ages. After cutting off large inputs, small relative speeds and small transverse derivatives, the two-step scattering map is a submersion in the angular variables (Supplement~\S2.3). Consequently, translates $P_{s+t_n}$ ($t_n\to\infty$) are precompact in every polynomial weight; their complete-time subsequential limits are called \emph{late paths}. Common attraction is equivalent to all late paths equaling the single constant path $G$.

The common stability argument linearizes~\eqref{eq:rescaled} along a background $F$ (either $F=(P+Q_0)/2$ for a nonlinear secant $h=P-Q_0$, or $F=G$ for the linearization):
\begin{equation}
\partial_s h = L_F h = -\gamma\nabla\cdot(xh) - \nu_F h + \mathcal{K}_F h.
\label{eq:linearized}
\end{equation}
Here $\mathcal K_F$ includes both gains and the partner loss. For $W=A_0+|x|^4$ its columns form a compact family for bounded input speeds on the late family. At infinity their $W$-norm minus $\nu_FW-4\gamma |x|^4$ is at most $-\kappa_4|x|^5+O(1+|x|^4)$. This yields strong compactness of normalized signed pasts and, on bounded pasts, uniform exponential tails $\sup_{s\le 0}\int e^{\xi|x|}\,d(P_s+|h_s|)\le C$ (Supplement~\S3.1). Call a radial selected profile $G$ \emph{past stable} (in either the radial or full centered sector) if every ancient ($s\le 0$) solution of~\eqref{eq:linearized} at $F=G$ with zero mass and momentum and uniformly bounded variation moments of every polynomial order vanishes identically.

\begin{proposition}[Past rigidity and openness]
\label{prop:rigidity}
Work in the radial sector or in the full centered space at $e<1$, with angular laws topologized in total variation.
\begin{enumerate}
\item[(i)] If $G$ is past stable, then along references converging to $G$ there exist $\delta_0,C,c>0$ such that $\|P_s-G_{e,b}\|_4\le Ce^{-cs}\|P_0-G_{e,b}\|_4$ whenever $\|P_0-G_{e,b}\|_4\le\delta_0$.
\item[(ii)] The property ``universal attraction together with past stability'' is open in $(e,b)$. In particular, it holds in a neighborhood of a law whenever $G$ is past stable and is the unique complete late path at that law.
\end{enumerate}
\end{proposition}

The proof (Supplement~\S3.2) argues by contradiction at a first-contact time $T_n\to\infty$, dividing $P-G_{e,b}$ by its fourth norm at $T_n$ to extract a nonzero bounded ancient linear solution at $G$.

\section{Near Elasticity: Fast Shape Relaxation and Slow Dilation}
\label{sec:nearelastic}

To prove Theorem~\ref{thm:nearelastic} at fixed $(N,b)$ as $e\uparrow 1$, we establish two facts uniformly over late paths: nonlinear convergence to the unique energy-balanced Maxwellian $M_*$, and linear past rigidity at $M_*$.

First, the area formula applied to the two-step gain map yields a uniform $L^{1+\eta}$ integrability bound for any $0<\eta<1/(2N)$ and $\gamma<c_0/10$ (Supplement~\S4.1). This small integrability gain suffices to pass the Boltzmann entropy $\int f\log f\,dx$ to the elastic limit $e\uparrow 1$, where a remote-past limit has constant entropy and is Maxwellian by detailed balance. At its conserved energy $E$ this Maxwellian $M_E$ minimizes entropy, so the entire elastic path equals it. Crucially, dividing the energy equation $E'=2\gamma E-(1-e^2)b_1J(P)$ by $\gamma>0$ at the limiting energy extrema \emph{before} taking $e\uparrow 1$ forces $2E=2b_1J(M_E)$, pinning all late paths to the single Maxwellian $M_*=M_{E_*}$.

Second, for an ancient solution of the elastic linearization at $M_*$ with zero mass and momentum and bounded polynomial moments, subtracting $a\partial_E M_{E_*}$ removes the constant signed energy $a$, leaving a perturbation $h$ orthogonal to all collision invariants $(1,x,|x|^2)$. Evolving a truncated adjoint test $\psi'=P_RLP_R\psi$ on $|x|\le R$ in $L^2(M_*dx)$ after subtracting the invariant projection of the initial test gives monotone dissipation of the Dirichlet form and weak convergence $\psi(T)\rightharpoonup 0$ as $R=T\to\infty$; pairing with $h(-T)$ forces $h\equiv 0$ (Supplement~\S4.2). Applying this rigidity to normalized secants or linear modes as $e_n\uparrow 1$ reduces any putative obstruction to the signed energy $a_n$, which obeys $a_n'/\gamma_n + a_n \to 0$ uniformly on $s\le 0$ and hence tends uniformly to zero by boundedness on the entire past. This gives uniqueness, global attraction, and past stability on $(e_1(N,b),1)$.

Finally, to separate the fast shape dynamics from the slow dilation mode (eigenvalue $-\gamma$), we write the exact equation for $z=S(P)-S(G_e)$ in the clock $\theta$:
\begin{equation}
\partial_\theta z = L_F^{\mathrm{col}}z - b_p\nabla\cdot(xz) - \frac{2J(F,z)}{J(g)}Q(g,g),
\end{equation}
where $g=S(G_e)$, $F=(S(P)+g)/2$, $L_F^{\mathrm{col}}=2Q(F,\cdot)$, and $Q(g,g)\to 0$ as $e\uparrow 1$. Because $z$ has zero energy, the contradiction limit at a rate violation annihilates all collision invariants and vanishes by elastic rigidity, yielding a common rate $\|S(P_s)-g\|_4\le Ce^{-c(s-s_0)}$ independent of $e$ and $f_0$. Integrating $a_P'+\gamma a_P=(d/2)J(S(P))$ for $\gamma<c/2$ isolates, with $a_e=E(G_e)^{-1/2}$ and $A$ as in Supplement~(4.4), the exact dilation factor $\ell(s)=a_e/(a_e+Ae^{-\gamma(s-s_0)})$, which corresponds to the time shift $\delta=Ae^{\gamma s_0}/(\gamma a_e)$ in original time (Supplement~\S4.3).

\begin{remark}[Comparison near elasticity]
Mischler and Mouhot~\cite[Eq.~(1.5), Theorem~1.1(iv)]{MM09} assume Lipschitz $b$; their global attraction threshold uses an initial third-moment bound. Their profile set in Sec.~2.1 uses finite energy and Eq.~(1.30) of that arXiv version. Read on compact tests it admits the incoming-flux roots of Theorem~\ref{thm:selection}. The moment argument in Step~1 of their Proposition~2.1 invokes Ref.~\cite[Proposition~3.1]{MM06}, which requires a locally time-integrable third moment along the path. Moreover, the strong 3D $L^3$ double-gain endpoint in Ref.~\cite[Lemma~6.10]{MM09} fails uniformly: at $e=1$ with uniform scattering, colliding opposite unit velocities with an outer partner at rest produces density $(\pi|x|)^{-1}$ on the unit ball, which is outside $L^3$. Smooth approximations converge narrowly through both gains; a uniform bound would pass to this limit by weak compactness. Our proof avoids this endpoint via the $L^{1+\eta}$ bound ($0<\eta<1/(2N)$).
\end{remark}

\section{Radial Attraction on a Connected Interval in 3D}
\label{sec:radial}

In three dimensions with uniform scattering ($b=(4\pi)^{-1}$), radial distributions depend only on speed $r=|x|$, with shell collision frequency $\nu(r,s)=M+m^2/(3M)$ ($M=\max(r,s)$, $m=\min(r,s)$). To contract radial differences $h=P-Q_0$ far from elasticity, we measure the speed law through the fourth-power hinge observable and its weighted $L^1$ norm (contrast random-dilation norms on the half-line~\cite{GackiStettner2022}, where no input-dependent collision rate or moving loss atom enters):
\begin{align}
U_h(w) &= \int_0^\infty (w^4-r^4)_+\,dh(r), \nonumber\\
\mathcal{N}_p(h) &= \int_0^\infty w^{p-5}|U_h(w)|\,dw, \qquad 0<p<4.
\label{eq:hinge_norm}
\end{align}
Because $\partial_{w^4}^2 U_h$ recovers the law of $r^4$, $\mathcal{N}_p$ is a norm on zero-mass radial measures of finite $p$th variation moment, with homogeneity $p$ under velocity dilation. Integrating by parts twice in $R=r^4$ in the linearized equation~\eqref{eq:linearized} at a radial background $F$ separates the diagonal loss atom $-\nu(w,s)\delta_{w^4}$ from a regular kernel $D(r,s,w)/(4r^6 s)$, where $K_w$ is the shell kernel for $(w^4-r^4)_+$, $D=\mathscr{D}(rs K_w)$ and $\mathscr{D}=(r\partial_r-1)(r\partial_r-5)$ (Supplement~\S5.1).

The decisive step is to charge the rescaling expansion $p\gamma$ directly against collisional mean-speed production. Let $K^{[1]}(r,s)$ be the shell average of~\eqref{eq:collision} for $\phi(x)=|x|$. If on a restitution strip we establish two uniform shell inequalities with a constant $\kappa>0$, positive shell radii, and $\epsilon_0=1.9\times 10^{-4}$,
\begin{align}
K^{[1]}(r,s) &\ge -\frac{2\kappa}{p}\,rs, \label{eq:speed_bound}\\
\frac{1}{4r^{p+1}s}\int_0^\infty w^{p-5}|D(r,s,w)|\,dw &\le \nu(r,s) - \kappa s - \epsilon_0 M,
\label{eq:column_bound}
\end{align}
then on any radial late past,~\eqref{eq:speed_bound} gives $(1/m_1)'\le -\gamma/m_1+\kappa/p$ and hence $p\gamma\le \kappa m_1(F)$ by integrating from $-\infty$: the uniform mean-speed floor on the whole past kills the boundary term. Combining this with~\eqref{eq:column_bound} along characteristics yields strict exponential contraction in rescaled time $\tau$:
\begin{equation}
\begin{aligned}
\partial_\tau \mathcal{N}_p(h) &\le [p\gamma - (\kappa+\epsilon_0)m_1(F)]\mathcal{N}_p(h)\\
&\le -\epsilon_0 m_1(F)\mathcal{N}_p(h).
\end{aligned}
\label{eq:hinge_decay}
\end{equation}
Integrating~\eqref{eq:hinge_decay} from $-\infty$ simultaneously eliminates all distinct radial late paths (taking $F=(P+Q_0)/2$) and all radial ancient linear modes (taking $F=G$). Compactness of $[0,171/256]$ and Proposition~\ref{prop:rigidity}(ii) then extend radial uniqueness, past stability, and fourth-weight exponential attraction to the open neighborhood~\eqref{eq:region} in $(e,b)$, proving Theorem~\ref{thm:radial}.

\begin{table}[t]
\caption{Weights $p$ and strip charges $\kappa$ establishing~\eqref{eq:speed_bound}--\eqref{eq:column_bound} across the entire interval $e\in[0,171/256]$ in 3D uniform scattering (overlapping at $e=1/2$).}
\label{tab:strips}
\centering\setlength{\tabcolsep}{1.45pt}\small
\begin{tabular}{@{}cll@{}}\hline\hline
$p$ & Endpoints in $256e$ & Strip charges $\kappa$ \\
\hline
$3/2$ & $0,68,86,102,128$ & $0.415,0.400,0.380,0.362$ \\
$5/3$ & $128,138,148,158,166,171$ & $0.366,0.350,0.335,0.315,0.298$ \\
\hline\hline\end{tabular}
\end{table}

Inequalities~\eqref{eq:speed_bound}--\eqref{eq:column_bound} are verified on the entire continuum $[0,171/256]$—not by pointwise interpolation—using exact algebraic decompositions over 26 parameter chambers in $(e,m/M)$, tensor Bernstein polynomial ratio bounds~\cite[Eqs.~(9)--(11)]{HZAW2019} that eliminate two variables before one-dimensional quadrature, and two computer-assisted enclosures sharing exact polynomials but using different reductions and explicit roundoff budgets (Table~\ref{tab:strips}; full chamber tables and error bounds in Supplement~Appendix~B).

Three obstructions explain the change of weight and the failure of the two charges near $e=1$ (Supplement~\S5.3):
\begin{enumerate}
\item[(a)] \emph{Failure of pointwise order.} For every $0<e<1$, the small-$w$ expansion of $K_{w,F}(r)$ violates convexity in $r^4$, allowing smooth positive decreasing radial data with $U_h\ge 0$ to develop negative $U_h$ immediately.
\item[(b)] \emph{Resting-partner sign change.} At a resting partner ($s\downarrow 0$), the signed column integral minus $\nu$ equals $\frac{(p+1)(3-p)}{p(4-p)}h(p)r$, so nonpositivity for $0<p<3$ requires $h(p)\le 0$. In uniform 3D, $h(3/2)>0$ at $e=2/3$, so the lower-strip weight cannot cover the entire interval. We switch to $p=5/3$ at $e=1/2$.
\item[(c)] \emph{Elastic barrier.} For $1\le p<4$, the elastic inequality $K^{[1]}(1,1)<0$ forces $\kappa\ge cp$ near elasticity in~\eqref{eq:speed_bound}, while applying~\eqref{eq:column_bound} to the exact dilation mode $h_d=\nabla\cdot(xG_e)$ (eigenvalue $-\gamma$) forces $cp\,m_1(G_e)\le (p+1)\gamma$, contradicting the uniform lower bound on $m_1(G_e)$ as $e\uparrow 1$.
\end{enumerate}

\section{Angular Stability, Nonlinear Response, and the Remaining Gap}
\label{sec:angular}

\subsection{Spectral characterization and instability pullback}

At any allowed law $(N,e,b)$ and radial selected profile $G$, let $X=\{h\in L^1_4:\int h=\int xh=0\}$ and let $\mathcal{T}(t)$ be the linearized flow~\eqref{eq:linearized} at $F=G$. Waiting one unit of time creates uniform sixth moments, allowing the decomposition $\mathcal{T}(T)=B_T+K_T$ ($T>1$), where $\|B_T\|=O(e^{-c_0(T-1)})$ is the decaying transport term and $K_T$ is compact on $L^1_4$ (Supplement~\S6.1). For sufficiently large $T$, the spectrum outside a small disk thus consists of isolated eigenvalues of finite algebraic multiplicity, and past stability in $X$ (or its radial sector or the kernel of rotation averaging) is equivalent to the absence of linearized modes $e^{\lambda s}h_0$ with $\RePart\lambda\ge 0$ and finite variation moments of every polynomial order (here $\lambda$ denotes a complex spectral exponent).

If a strictly growing mode ($\RePart\lambda>0$) exists, a local expanding cone argument on secants of positive trajectories (analogous to saddle-avoidance constructions~\cite{LeePanageas2017,MusatBoumal2026}) shows that no pair of trajectories staying within fifth-weight distance $\epsilon$ of $G$ can differ in the expanding cone (Supplement~\S6.2). To rule out global attraction rather than merely local trapping, we prove backward uniqueness and dense range for the linear evolution along \emph{nonstationary} positive base trajectories with a uniform exponential moment on each finite window via an Ovsyannikov-type exponential scale estimate~\cite{Finkelshtein2014} on $\mathcal{E}_a(h)=\int e^{a|x|}d|h|$. Consequently, the closed set $\mathcal{A}_n$ of initial data remaining within $\epsilon$ of $G$ after time $n$ has empty relative interior in both the centered probability densities $\mathcal{P}_2\subset L^1_2$ and their Schwartz subspace; Baire category then yields Theorem~\ref{thm:angular}(iii). Moreover, collective compactness~\cite{ChandlerWildeLindner2010} shows that strict growth persists along converging laws and radial references (Supplement~\S6.3).

\subsection{All angular degrees at complete inelasticity}

At uniform 3D scattering with $e=0$, every radial late past has a nonincreasing volume density $f_G(r)$ (Supplement~\S7), so the radial reference $G$ is a probability mixture of uniform solid balls with mean radius $\frac{4}{3}m_1(G)$, while~\eqref{eq:speed_bound} at $e=0$ sharpens to $K^{[1]}\ge -0.54rs$, giving $1\le 0.27m_1(G)$.

For spherical harmonic degree $j=1$ (dipole), momentum conservation requires switching to the cumulative dipole observable $F(w)=\int_{r<w}r\,dh_1(r)$. Here $h_1$ is the signed speed law projected onto a first harmonic. Its regular kernel obeys $\int_0^\infty|K(r,s,w)|\,dw\le \nu(r,s)-0.59M$ (verified by Bernstein and projective bounds in Supplement~\S7.1), leaving decay rate $\ge 0.59m_1(G)-2\ge 0.05m_1(G)>0$.

For all degrees $j\ge 2$ simultaneously, two universal Legendre bounds,
\begin{equation}\begin{aligned}
|P_j(u)|&\le \max\!\left(\tfrac{1}{2},\,\tfrac{3u^2-1}{2}\right), \\
\frac{2|P_j'(u)|}{j(j+1)}&\le \max\!\left(\tfrac{1}{3},\,|u|\right),
\end{aligned}
\end{equation}
yield a degree-independent envelope for $T_j^B$, the two gains minus partner loss projected onto degree $j$ and averaged over a uniform unit-ball partner with frequency $\nu_B$:
\begin{equation}
\nu_B(r) - r^{-1}\int_0^\infty t\,|T_j^B(r;dt)| \ge 0.2025 + 0.024.
\label{eq:ball_envelope}
\end{equation}
The inequality is proved on overlapping slow ($0<r\le 3/2$) and fast ($r\ge 16/11$) regimes by two independent interval enclosures (Supplement~\S\S7.2--7.5). Averaging~\eqref{eq:ball_envelope} over the solid-ball mixture of $G$ pays $0.27m_1(G)\ge 1$ for the dilation drift and leaves a positive decay margin $0.032m_1(G)>0$ for every $j\ge 2$. Together with Theorem~\ref{thm:radial} ($j=0$), this proves full past stability at uniform 3D $e=0$, and Proposition~\ref{prop:rigidity}(i) yields Theorem~\ref{thm:angular}(i).

\subsection{Angular excess dissipation and why linear stability is not full attraction}

Writing $Z=P-\bar{P}$ and $Y=\bar{P}-G$, rotational equivariance decouples the radial average equation as
\begin{equation}
\partial_s Y = L_{(\bar{P}+G)/2}Y + \mathcal{R}Q(Z,Z),
\label{eq:radial_forced}
\end{equation}
while Fourier representation of $|x-y|^3$ gives the exact Pythagorean split $J(P)=J(\bar{P})+J(Z)$ with
\begin{equation}
L(P) = dJ(Z) = d c_N \int_{\mathbb R^N}\frac{|\widehat Z(\xi)|^2}{|\xi|^{N+3}}\,d\xi>0\quad(Z\ne0)
\label{eq:L_fourier}
\end{equation}
for a dimensional constant $c_N>0$ (Supplement~\S8). Thus the angular forcing $\mathcal{R}Q(Z,Z)$ contributes $-L(P)$ to the radial energy derivative, giving~\eqref{eq:energy_split}. Unlike the conjectured monotonicity of relative entropy along trajectories~\cite{Htheorem,MegiasSantos2020}, Eq.~\eqref{eq:L_fourier} is an exact instantaneous comparison at fixed speed law.

In the radial region~\eqref{eq:region}, backward uniqueness and radial contraction imply that $L(P_{s_j})\to 0$ along $s_j\to\infty$ forces $P_{s_j+u}\to G$ on every fixed window in $u$, and $P_s\to G$ in $L^1$ is equivalent to $\|P_s-\bar{P}_s\|_{L^1}\to 0$, to $L(P_s)\to 0$, and to $\limsup_{s\to\infty}\int_s^{s+T}R(P_v)\,dv\le 0$ for a single fixed $T>0$ (Supplement~\S8.1). Near any law in~\eqref{eq:region} without angular modes in $\RePart\lambda\ge 0$, compactness of the trace at $t=0$ yields the one-time weak-observation basin test ($E\le B$, $m_1\ge a$, $d_{\mathrm{BL}}(P_0,\bar{P}_0)<\eta$) and the sustained-dissipation lower bound~\eqref{eq:sustained} for any nonconverging orbit (Theorem~\ref{thm:angular}(ii); Supplement~\S8.2).

Furthermore, the history of $L$ quantitatively controls both the angular and radial errors in~\eqref{eq:region}: on uniform 3D $[0,171/256]$, dual Lipschitz bounds (cf.~\cite{VayerGribonval2021}) give $\mathcal{N}_p(Y_s)\le Ce^{-c(s-s_0)}\mathcal{N}_p(Y_{s_0})+C\int_{s_0}^s e^{-c(s-v)}L(P_v)^{1/3}\,dv$ (Supplement~\S8.3), and after shrinking $\epsilon$ if necessary, a contradiction argument gives linear-in-$L$ control throughout~\eqref{eq:region} after late entry, with $t,t_0$ in the rescaled clock (Supplement~\S9.2):
\begin{equation}
\begin{aligned}
&\|Z_t\|_6^2 + \|Y_t\|_4 + |R(P_t)| \\
&\quad\le C\!\left[e^{-2\omega(t-t_0)} + \int_{t_0}^t e^{-2\omega(t-v)}L(P_v)\,dv\right].
\end{aligned}
\label{eq:L_control}
\end{equation}

Why, then, does linear stability of all angular degrees at $e=0$ not yet prove global nonlinear attraction? Two concrete mechanisms block a direct closure:
\begin{enumerate}
\item[(1)] \emph{Transient growth of normalized angular excess.} At any allowed law, mixing a smooth compactly supported nonradial core $P_*$ with a distant radial shell, $P=(1-M^{-2})P_*+M^{-2}D_M B$ ($M\gg 1$) produces smooth compactly supported data for which the dilation-invariant ratio $\Lambda(P)=J(Z)/E^{3/2}$ has strictly positive initial derivative $\Lambda'>0$ (Supplement~\S8.4).
\item[(2)] \emph{Possible finite-amplitude compensation.} Under the hypotheses of Theorem~\ref{thm:angular}(ii), on a compact invariant set of late states separated from $G$, every invariant probability $\pi$ satisfies the exact balance $\int R\,d\pi = \int L\,d\pi \ge c_* > 0$. Integrating~\eqref{eq:L_control} yields $\int |R|\,d\pi \le C_2\int L\,d\pi$, which is compatible with $\int R\,d\pi=\int L\,d\pi$ whenever $C_2\ge 1$. Ruling out a separated nonradial attractor by a gain estimate requires showing that the \emph{signed} radial response $\int R\,d\pi$ is strictly smaller than $\int L\,d\pi$.
\end{enumerate}

\section{Determining Observations and First-Boundary Dichotomy}
\label{sec:boundary}

What finite set of macroscopic observables determines whether a cooling gas returns to $G$? On complete late paths at fixed $(N,b)$ a finite vector $\mathbf{M}$ of rms shape moments ($2\le|\alpha|\le K(N,b)$) sampled at fixed spacing $\Delta>0$ controls the full fourth-weight difference uniformly in $e\in(0,1)$ (and $e=0$ in 3D), with memory time growing as $\gamma^{-1}$ (Supplement~\S9.1; compare the generic delay observables of Ref.~\cite{KKZ2021}):
\begin{equation}
\begin{aligned}
\|P_t-Q_{0,t}\|_W &\le C\sup_{j\ge0}e^{-c_1\gamma j\Delta}|\Delta_j\mathbf M|,\\
\Delta_j\mathbf M&=\mathbf M(P_{t-j\Delta})-\mathbf M(Q_{0,t-j\Delta}).
\end{aligned}
\end{equation}
Away from elasticity, forward histories of finitely many raw even speed moments $\{m_{2j}(P)\}_{j=1}^K$ already detect deviations from a prescribed radial late path, including angular deviations (because angular energy drains the radial equation~\eqref{eq:radial_forced}), and at each fixed law initial invariance under a discrete $m$-fold planar rotation with $m>K$ for the order in Supplement~(9.4) forces exponential relaxation to the continuous circle average—yielding weak attraction in 2D and axial symmetry in 3D (Supplement~\S9.2). For the normalized pressure anisotropy $C=\int xx^\top dS-I/N$, elliptically contoured states satisfy $C:H\ge |C|^2$, where $H$ is the trace-free relative-velocity tensor weighted by $|u|$ and normalized by $J(S)$. If all late states are ellipsoidal this forces isotropization; however, for general Cauchy data, matching the entire speed law and all moments through any prescribed order $k$ still allows distinct initial pressure derivatives, obstructing exact finite-moment closure~\cite[Sec.~4]{GST2017} (Supplement~\S9.3).

Finally, combining openness (Proposition~\ref{prop:rigidity}), persistence of strict growth (Sec.~\ref{sec:angular}), and minimal compact invariant sets gives a sharp classification of how universal attraction can fail (Supplement~\S10).

\begin{theorem}[First-boundary dichotomy]
\label{thm:boundary}
Fix either the radial sector or the full centered space. Along any continuous path of allowed laws ($e<1$, angular laws continuous in variation) leaving the open set where universal attraction and past stability hold simultaneously, at the first boundary law at least one of the following occurs:
\begin{enumerate}
\item[(i)] At a radial selected profile, the linearization~\eqref{eq:linearized} has a nonzero mass- and momentum-free neutral harmonic mode $e^{i\xi s}v$ ($\xi\in\mathbb{R}$) with finite variation moments of every polynomial order.
\item[(ii)] A compact invariant set at positive fourth-norm distance from the radial reference carries a recurrent isolated solution.
\end{enumerate}
In the full space, at any fixed law in the 3D radial region~\eqref{eq:region} with no purely imaginary angular mode, common attraction fails if and only if there is a strictly growing angular mode or a separated recurrent isolated solution.
\end{theorem}

Three concrete open problems remain: bridging the restitution gap between $171/256$ and the near-elastic threshold $e_1(3,b_{\mathrm{unif}})$ in three dimensions (note that finite-window temperature fits at $e=0,1/2$~\cite[Sec.~5.1.2, Fig.~2]{LLW2023} do not resolve late-time shape or angular stability), extending non-near-elastic attraction beyond nearly uniform 3D scattering, and deciding whether a finite-amplitude nonradial recurrent state sustaining~\eqref{eq:sustained} can exist even where all linear angular modes decay.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing numerical computing services and AI infrastructure. The \href{https://zenodo.org/records/25894567/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25894567}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations and to the numerical experiments. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}


\begin{thebibliography}{99}
\bibitem{ErnstBrito2002}
M. H. Ernst and R. Brito, Scaling Solutions of Inelastic Boltzmann Equations with Over-populated High Energy Tails, \href{https://arxiv.org/abs/cond-mat/0112417v3}{arXiv:cond-mat/0112417v3} (2002).

\bibitem{MMR06}
S. Mischler, C. Mouhot, and M. Rodriguez Ricard, Cooling Process for Inelastic Boltzmann Equations for Hard Spheres, Part I: The Cauchy Problem, J. Stat. Phys. \textbf{124}, 655--702 (2006), \href{https://doi.org/10.1007/s10955-006-9096-9}{DOI 10.1007/s10955-006-9096-9}, \href{https://arxiv.org/abs/math/0607535v1}{arXiv:math/0607535v1}.

\bibitem{MM06}
S. Mischler and C. Mouhot, Cooling Process for Inelastic Boltzmann Equations for Hard Spheres, Part II: Self-Similar Solutions and Tail Behavior, J. Stat. Phys. \textbf{124}, 703--746 (2006), \href{https://doi.org/10.1007/s10955-006-9097-8}{DOI 10.1007/s10955-006-9097-8}, \href{https://arxiv.org/abs/math/0607536v1}{arXiv:math/0607536v1}.

\bibitem{MM09}
S. Mischler and C. Mouhot, Stability, Convergence to Self-Similarity and Elastic Limit for the Boltzmann Equation for Inelastic Hard Spheres, Commun. Math. Phys. \textbf{288}, 431--502 (2009), \href{https://doi.org/10.1007/s00220-009-0773-9}{DOI 10.1007/s00220-009-0773-9}, \href{https://arxiv.org/abs/math/0701449v1}{arXiv:math/0701449v1}.

\bibitem{BenNaimMachta2005}
E. Ben-Naim and J. Machta, Stationary states and energy cascades in inelastic gases, \href{https://doi.org/10.1103/PhysRevLett.94.138001}{Phys. Rev. Lett. \textbf{94}, 138001 (2005)}, \href{https://arxiv.org/abs/cond-mat/0411743v1}{arXiv:cond-mat/0411743v1}.

\bibitem{BenNaimMachtaMachta2005}
E. Ben-Naim, B. Machta, and J. Machta, Power-law velocity distributions in granular gases, \href{https://doi.org/10.1103/PhysRevE.72.021302}{Phys. Rev. E \textbf{72}, 021302 (2005)}, \href{https://arxiv.org/abs/cond-mat/0504187v1}{arXiv:cond-mat/0504187v1}.

\bibitem{ImbertSilvestreVillani2024}
C. Imbert, L. Silvestre, and C. Villani, On the Monotonicity of the Fisher Information for the Boltzmann Equation, \href{https://arxiv.org/abs/2409.01183v1}{arXiv:2409.01183v1} (2024).

\bibitem{BolleyCarrillo2006}
F. Bolley and J. A. Carrillo, Tanaka Theorem for Inelastic Maxwell Models, \href{https://arxiv.org/abs/math/0604332v1}{arXiv:math/0604332v1} (2006).

\bibitem{ABCLT2024}
R. Alonso, V. Bagland, J. A. Ca\~nizo, B. Lods, and S. Throm, One-dimensional inelastic Boltzmann equation: Stability and uniqueness of self-similar $L^1$-profiles for moderately hard potentials, \href{https://arxiv.org/abs/2408.04069v1}{arXiv:2408.04069v1} (2024).

\bibitem{BGP}
A. V. Bobylev, I. M. Gamba, and V. A. Panferov, \emph{Moment inequalities and high-energy tails for Boltzmann equations with inelastic interactions}, \href{https://arxiv.org/abs/math-ph/0306014v2}{arXiv:math-ph/0306014v2}, Theorem 1 and remark after Theorem 2.

\bibitem{AJL}
G. An, J. W. Jang, and D. Lee, \emph{Quantitative pointwise estimates of the cooling process for inelastic Boltzmann equation}, \href{https://arxiv.org/abs/2406.15077v4}{arXiv:2406.15077v4} (2025), Lemma 3.2, (3.4).

\bibitem{LW}X. Lu and B. Wennberg, \emph{Solutions with increasing energy for the spatially homogeneous Boltzmann equation}, Nonlinear Anal. Real World Appl. \textbf{3}, 243--258 (2002), \href{https://doi.org/10.1016/S1468-1218(01)00026-8}{DOI 10.1016/S1468-1218(01)00026-8}.

\bibitem{BBBC}
G. Basile, D. Benedetto, L. Bertini, and E. Caglioti, \emph{Asymptotic probability of energy increasing solutions to the homogeneous Boltzmann equation}, \href{https://arxiv.org/abs/2202.07311v2}{arXiv:2202.07311v2}, Section 7, Definition 7.2 and Theorem 7.3.

\bibitem{AL}
R. J. Alonso and B. Lods, \emph{Two proofs of Haff's law for dissipative gases: the use of entropy and the weakly inelastic regime}, \href{https://arxiv.org/abs/1104.4877v1}{arXiv:1104.4877v1}, Theorem 1.8 and Proposition 2.1.

\bibitem{GackiStettner2022}
H. Gacki and \L. Stettner, Stability of measure solutions to a generalized Boltzmann equation with collisions of a random number of particles, \href{https://arxiv.org/abs/2205.14658v1}{arXiv:2205.14658v1} (2022).

\bibitem{HZAW2019}
T. Hamadneh, H. Al-Zoubi, H. Alzaareer, and R. Wisniewski, Optimization and Positivity Certificates of Rational Functions using Bernstein Form, \href{https://arxiv.org/abs/1906.11037v1}{arXiv:1906.11037v1} (2019).

\bibitem{LeePanageas2017}
J. D. Lee, I. Panageas, G. Piliouras, M. Simchowitz, M. I. Jordan, and B. Recht, First-order Methods Almost Always Avoid Saddle Points, \href{https://arxiv.org/abs/1710.07406v1}{arXiv:1710.07406v1} (2017).

\bibitem{MusatBoumal2026}
A.-A. Mu\c{s}at and N. Boumal, A non-autonomous center-stable set theorem for saddle avoidance in optimization, \href{https://arxiv.org/abs/2603.02782v2}{arXiv:2603.02782v2} (2026).

\bibitem{Finkelshtein2014}
D. Finkelshtein, Around Ovsyannikov's method, Eqs.~(2.9)--(2.13), \href{https://arxiv.org/abs/1412.8628v1}{arXiv:1412.8628v1} (2014).

\bibitem{ChandlerWildeLindner2010}
S. N. Chandler-Wilde and M. Lindner, Limit Operators, Collective Compactness, and the Spectral Theory of Infinite Matrices, \href{https://arxiv.org/abs/1005.0166v2}{arXiv:1005.0166v2} (2010).

\bibitem{Htheorem}M. I. Garc\'ia de Soria, P. Maynar, S. Mischler, C. Mouhot, T. Rey, and E. Trizac, \emph{Towards an \(H\)-theorem for granular gases}, \href{https://arxiv.org/abs/1508.06838v1}{arXiv:1508.06838v1} (2015), Sec.~IV, Eq.~(42).

\bibitem{MegiasSantos2020}
A. Meg\'ias and A. Santos, Kullback--Leibler Divergence of a Freely Cooling Granular Gas, \href{https://arxiv.org/abs/2010.03357v2}{arXiv:2010.03357v2} (2020).

\bibitem{VayerGribonval2021}
T. Vayer and R. Gribonval, Controlling Wasserstein Distances by Kernel Norms with Application to Compressive Statistical Learning, \href{https://arxiv.org/abs/2112.00423v3}{arXiv:2112.00423v3} (2023).

\bibitem{KKZ2021}
V. Kalantarov, A. Kostianko, and S. Zelik, Determining functionals and finite-dimensional reduction for dissipative PDEs revisited, \href{https://arxiv.org/abs/2111.04125v1}{arXiv:2111.04125v1} (2021).

\bibitem{GST2017}
V. K. Gupta, P. Shukla, and M. Torrilhon, Higher-order moment theories for dilute granular gases of smooth hard-spheres, \href{https://arxiv.org/abs/1701.09052v2}{arXiv:1701.09052v2} (2017).

\bibitem{LLW2023}
R. Li, Y. Lu, and Y. Wang, Hermite spectral method for the inelastic Boltzmann equation, \href{https://arxiv.org/abs/2301.05850v2}{arXiv:2301.05850v2} (2023).

\bibitem{TorchbearerWen2026}
J. Wen, M. Liu, and C.-K. Duan, Autonomous theoretical research with persistent memory and blinded verification, Zenodo v1.1.0 (2026), \href{https://doi.org/10.5281/zenodo.25660333}{DOI 10.5281/zenodo.25660333}.

\end{thebibliography}
\end{document}